\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[Finitely many perpendicular beams]{Irrational right triangles with finitely many perpendicular beams}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
In a right triangle with acute angle $\alpha$, the leg opposite $\alpha$ is covered, up to a null set, by the bases of
countably many periodic strips of perpendicular billiard trajectories (\emph{beams}), and when $\alpha/\pi$ is irrational
there are infinitely many of them unless $4\cos^2\alpha$ is a unit of $\Z[4\cos^2\alpha]$. We show that finitely many beams
do occur at irrational angles: in every interval $(\pi/(2m+1), \pi/(2m))$, $m \ge 2$, there are such angles in two explicit
families, each member the unique root of a trigonometric equation in an explicit window, with an explicit tiling of the leg
by its beams. The first family accumulates at $\pi/(2m)$; the second has one member for each $j < m$, with $2j$ beams. A
third family has four beams. These angles lie below $\pi/4$; a certified census finds many more, also above $\pi/4$. We also
show that at every irrational angle with finitely many beams the beams come in mirror-image pairs, one of which ends at a
coincidence of grazes of the two acute vertices; this gives a second, local proof of the unit condition.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with right-angle vertex $R$ and acute angle $\alpha$ at the vertex $O$, and let $L_1 = RA$ be
the leg opposite $O$. A billiard trajectory leaving $L_1$ perpendicularly is periodic for almost every starting point
\cite{CHK}, and the periodic ones come in open strips, so $L_1$ is covered, up to a null set, by the bases of countably many
maximal strips: the \emph{beams} of $L_1$. Write $n(\alpha) \in \{1, 2, \dots, \infty\}$ for their number
\cite[Def.~2.1]{BN}. When $\alpha/\pi$ is rational, $n(\alpha)$ is finite \cite[Prop.~3.4]{Orph}. When $\alpha/\pi$ is
irrational the unfolding has infinite area and one expects $n(\alpha) = \infty$; the companion note \cite{BN} proves this
whenever $\sigma := 4\cos^2\alpha$ is not a unit of $\Z[\sigma]$ \cite[Thm.~1.1]{BN}, in particular for almost every
$\alpha$ \cite[Cor.~1.2]{BN}. It leaves open the angles at which $\sigma$ is a unit. This paper is about those angles.
There $n(\alpha) < \infty$ would say that the return map to the leg is an involution with finitely many pieces.
Equivalently, the periodic perpendicular orbits from $L_1$ have bounded period: with finitely many beams the periods take
finitely many values, while infinitely many beams have infinitely many distinct sequences of hits, hence hit sequences of
unbounded length. On the unfolding, $n(\alpha) < \infty$ says that the leaves of this direction that cross the leg fill, up
to a null set, finitely many cylinders of finite total area: a finite cylinder decomposition of part of one direction on a
surface of infinite genus and infinite area. This is the configuration that the proof of \cite[Lemma~12]{Tro05} sets out to
exclude for $\pi/4 < \alpha < \pi/3$ (it occurs there; see below).

For irrational $\alpha/\pi$ the unfolding is a translation surface of infinite genus (for every irrational polygon it is the
Loch Ness monster, the orientable surface of infinite genus with one end \cite{Val09}), and its straight-line flow is much
less understood than in the rational case: much of what is known comes from approximating the polygon by rational ones
\cite{Tro09}, the perpendicular direction of a right triangle being an exception, studied directly \cite{CHK, Tro05} (for
$\pi/6 < \alpha < \pi/4$, \cite[Thm.~1]{Tro05} had shown that the midpoint of a perpendicular periodic beam in the rhombus
obtained by reflecting $T$ in its legs hits the right-angle vertex), and the theory of such infinite-type surfaces is recent
\cite{DHV24}. By \cite{CHK} the return map is periodic almost everywhere; on an infinite translation surface such a map can
be completely periodic with unbounded periods \cite[Exercise~4.3.4]{DHV24}.
On the infinite-type surfaces studied so far, a periodic direction typically comes from a parabolic affine symmetry and
decomposes the whole surface into infinitely many cylinders or into strips (the infinite staircase \cite{HHW13}; cf.\
\cite{DHV24}). The unfolding of an irrational polygon has no parabolic symmetry, its Veech group being a non-discrete
subgroup of $SO(2, \R)$ \cite{Val12}; the cylinders here are found by direct construction and fill only part of one
direction. Explicit trigonometric equations with a unique root in a window also isolate irrational isosceles triangles in
which every orbit leaving the base in one direction returns to it after one of two fixed numbers of bounces
\cite{SBJ24, ZSBJ23}; there the return map is an irrational rotation and the orbits are not periodic, here it is an
involution with finitely many pieces.

\subsection*{Finite partitions exist}
Theorem~A gives explicit families of irrational angles with finitely many beams in every interval $(\pi/(2m+1),
\pi/(2m))$, $m \ge 2$; those of (F) accumulate at $\pi/(2m)$.

\begin{theoremA}
Let $m \ge 2$, and write $\varepsilon := \pi - 2m\alpha$.
\begin{enumerate}
\item[(F)] For every $J \ge 1$, put $b_i := 2\cot\alpha \sum_{l=1}^{i} \sin(l\varepsilon)$ \textup{(}the height whose trajectory, after $i$ hits on copies
of $L_1$, runs into the vertex $O$\textup{)}. The equation $b_J = 1$ is equivalent to
\begin{equation}\label{eq:F}
(-1)^J \cos\alpha\,\sin\bigl((2J+1)m\alpha\bigr) = \sin\bigl((m-1)\alpha\bigr)
\end{equation}
and has exactly one root with $0 < \varepsilon < \pi/(2mJ+1)$, i.e.\ $\alpha \in (J\pi/(2mJ+1), \pi/(2m))$. At this root $\alpha/\pi \notin \Q$ and $n(\alpha) = 2J$: the
leg is tiled by the $J$ fans $(b_{i-1}, b_i)$, $i = 1, \dots, J$ \textup{(}$b_0 = 0$, $b_J = 1$\textup{)}, and a trajectory
leaving $L_1$ at a height $s$ in the $i$-th fan returns to $L_1$ perpendicularly at height $b_{i-1} + b_i - s$ after $2i$ hits
on copies of $L_1$ \textup{(}$4mi + 1$ reflections\textup{)}.
\item[(ST)] For every $j \ge 1$ with $m \ge \max(2, j+1)$, put $\eta_i := 1 - \frac{2}{\sin^2\alpha}\bigl[\sin^2(i\alpha) -
\cos\alpha\sin(i\alpha)\sin(\varepsilon + (i-1)\alpha)\bigr]$ \textup{(}the height whose trajectory reaches an image of
$A$ at its $2i$-th hit on a copy of $L_1$ if $2i \le m$, and at its $(2m + 1 - 2i)$-th otherwise\textup{)}. The equation $\eta_j = 0$ is equivalent to
\begin{equation}\label{eq:ST}
\Theta_j(\alpha) := 2\cos\alpha\,\sin(j\alpha)\,\sin\bigl((2m-j+1)\alpha\bigr) + \sin^2\alpha - 2\sin^2(j\alpha) = 0
\end{equation}
and has exactly one root in $(\pi/(2m+1), \pi/(2m))$. At this root $\alpha/\pi \notin \Q$ and $n(\alpha) = 2j$: the leg is
tiled by the $j$ fans $(\eta_i, \eta_{i-1})$, $i = 1, \dots, j$ \textup{(}$\eta_0 = 1$, $\eta_j = 0$\textup{)}, and a
trajectory leaving $L_1$ at a height $s$ in the $i$-th fan returns to $L_1$ perpendicularly at height $\eta_{i-1} + \eta_i - s$
after $4i - 2$ hits on copies of $L_1$ if $2i - 1 \le m$, and after $4(m - i + 1)$ hits if $2i - 1 > m$. For $m \le j$
no root of \eqref{eq:ST} in the window carries this partition \textup{(}Remark~\ref{rem:ST}(b)\textup{)}.
\end{enumerate}
\end{theoremA}

Since the window of (F) shrinks to $0$ as $J \to \infty$, its roots accumulate at $\pi/(2m)$ from below, with $2J \to \infty$
beams: every angle $\pi/(2m)$, $m \ge 2$, is a limit of irrational angles with finitely many beams. We call (F) the \emph{flip}
family: on each fan the trajectory zigzags out and flips back (Figure~\ref{fig:zigzag}); (ST) is the \emph{staircase}
family (Figure~\ref{fig:staircase}). Table~\ref{tab:examples} lists a few members of each.

Write
\[ x := \frac{2\alpha}{\pi} = \frac{1}{m + G}, \qquad m = \lfloor 1/x \rfloor \ge 1,\quad G \in [0, 1), \]
and call $m$ the \emph{panel} of $\alpha$; the angles of Theorem~A lie in $\alpha \in (\pi/(2m+1), \pi/(2m))$, i.e.\ $G \in (0,
\frac12)$.

The two families meet once:
\eqref{eq:F} with $J = 1$ and \eqref{eq:ST} with $j = 1$ are the same equation, $\cot\alpha\,\sin 2m\alpha = \frac12$, whose
root has the two beams $(0, \frac12)$ and $(\frac12, 1)$ (for $m = 2$, $\sigma = 1 + \sqrt2$; see \cite[Sect.~5]{BN}).
Proposition~\ref{prop:W} gives a third family, of a different shape, with four beams; we call it the \emph{winding}
family W. Its lower fan neither zigzags nor descends a staircase: it repeats one step four times. So shapes other than those
of Theorem~A also form families, although the natural generalisation of this one fails (Remark~\ref{rem:W},
Section~\ref{sec:open}).

All these angles have $m \ge 2$ and $G < \frac12$; in particular they are below $\pi/4$. Finite partitions also occur
outside this range, and in quantity: the certified census of Section~\ref{sec:census}, of the finite partitions with at most
six beams that it can find, has $349$ irrational angles in the first panel $m = 1$, $180$ of them in $(\pi/4, \pi/3)$, and
$37$ more with $G > \frac12$ in panel $2$; with more beams there are also some with $G > \frac12$ in panels $3$, $5$ and
$10$. On $(\pi/4, \pi/3)$, \cite[Lemma~12]{Tro05} asserts $n(\alpha) = \infty$; the
first counterexamples, with $8$ and $10$ beams, are in \cite[Prop.~A.1]{BN}, and \cite[Rem.~5.3]{BN} explains the
normalisation and locates the gap in its proof.

\subsection*{Where the unit comes from}
By \cite[Thm.~1.1]{BN}, $\sigma$ is a unit at every angle of Theorem~A. Our second result says where the unit comes from. An
\emph{image} of a vertex is its image under the group generated by the reflections in the side lines of $T$, and a
trajectory is \emph{unfolded} by reflecting $T$ across each side it hits, so that it becomes a straight line.

\begin{theoremB}
Let $\alpha/\pi \notin \Q$ and $n(\alpha) < \infty$. Then for some fan, as the launch height tends to its lower end from
inside the fan, the unfolded trajectories tend to a horizontal line through an image of $A$ and an image of $O$. In
particular $\sigma$ is a unit of $\Z[\sigma]$.
\end{theoremB}

This is a second proof of \cite[Thm.~1.1]{BN}, from the fan structure \cite[Prop.~3.2]{BN} alone: the proof there sums a
relation over all the fans, while this one finds the unit at a single fan end, on the limit of realised trajectories, and so
locates the coincidence. It also explains the shape of the families: in each, every condition for the fans to fit together
holds identically but one, and the remaining one is such a coincidence (Section~\ref{sec:polygon}).
Exactly one fan carries the coincidence (Proposition~\ref{prop:onemixed}).

\subsection*{The idea}
A finite partition is a tiling of $L_1$ by fans, and \cite[Prop.~3.2]{BN} shows each fan is symmetric about the height
whose trajectory runs into an image of the right-angle vertex. Inside a panel, unfolding only across the hypotenuse and the other leg turns the billiard
into a billiard in a locally convex polygon $P$ circumscribed about a circle, whose sides are the copies of $L_1$
(Section~\ref{sec:polygon}). A trajectory in $P$ is determined by two numbers, its direction and its moment about the
centre, and both obey explicit recursions; a fan is a palindromic sequence of side steps, and the tiling closes when the end
of one fan meets the end of the next. For the families of Theorem~A every junction but one is automatic, and the remaining
one is the defining equation; Lemma~\ref{lem:parity} shows that such a coincidence already forces the unit condition, and
Theorem~B that every finite partition has one. For (ST) a mirror symmetry of the staircase reduces every
constraint to a sign in one sequence $\eta_0, \dots, \eta_m$, which falls and then rises.
For (ST) and Proposition~\ref{prop:W} irrationality compares the root with its Galois conjugates: the defining equation is
positive on $(0, \pi/(2m+1)]$, where a conjugate of a rational root would have to lie; for (F) the equation has roots below
its window, and the comparison works after sharpening the bound on the denominator and moving the conjugate to $\pi/q$ by a
symmetry of the equation.

As $m \to \infty$ with the position of $\alpha$ in its panel fixed, the step calculus of $P$ has a limit, a piecewise isometry of
$\Z \times \R$; a companion paper in preparation \cite{Corr} will show that the finite partitions of large panels are governed by its finite
points, and that the families of Theorem~A converge to such points (for (ST) the limit is computed in
Remark~\ref{rem:ST}(a)). This note does not use it.

\subsection*{Organisation}
Section~\ref{sec:setting} recalls fans from \cite{BN}. Section~\ref{sec:polygon} sets up the
polygon $P$ and its step calculus, shows how a partition is assembled and why an $A$--$O$ junction forces a unit, and proves
that every finite partition has one (Theorem~B). Section~\ref{sec:families} proves Theorem~A and states Proposition~\ref{prop:W}.
Section~\ref{sec:census} reports the census, and Section~\ref{sec:open} lists open problems. Appendix~\ref{app:W} proves
Proposition~\ref{prop:W} and Appendix~\ref{app:computer} describes how the census is certified. All proofs are by hand; the
census and the other numerical statements in Section~\ref{sec:census}, in remarks and in Section~\ref{sec:open} are computations, and no proof uses them.

\section{Fans}\label{sec:setting}

We use the setting of \cite{BN}. Place $R = 0$, $A = i$, $O = -\cot\alpha$, so that $L_1 = [0, i]$; let $\alpha/\pi \notin
\Q$ and $u := e^{2i\alpha}$. For $s \in (0, 1)$ let $w(s)$ be the sequence of sides hit by the trajectory leaving $is$
horizontally, up to its first perpendicular return to $L_1$, if this happens before a vertex is hit; a \emph{beam} is a
maximal open interval on which $w$ is defined and constant \cite[Def.~2.1]{BN}.

In \cite{BN} the beams are studied on a folded surface, the quotient of the unfolding of $T$ by the symmetries that preserve
the horizontal line field, on which the images of $R$ are cone points; we need only the following consequence, stated in
the triangle.

\begin{proposition}[{\cite[Prop.~3.2]{BN}}]\label{prop:fans}
Suppose $n(\alpha) < \infty$. Then $n(\alpha) = 2N$ is even, and there are heights $0 = b_0 < b_1 < \dots < b_N = 1$ such
that, for each $k$, with $c_k := b_{k-1} + b_k$, the trajectory from $c_k/2$ runs into an image of $R$, the halves $(b_{k-1},
c_k/2)$ and $(c_k/2, b_k)$ are beams, and a trajectory leaving at a height $s$ in either half returns perpendicularly at height
$c_k - s$.
\end{proposition}

We call $(b_{k-1}, b_k)$ a \emph{fan}. (In \cite{BN} the number of fans is called $m$; here $m$ is the panel.) The ends
$b_k$ are singular heights: the trajectory from $b_k$ runs into an image of $O$ or of $A$. So a finite partition is a tiling of $(0, 1)$ by
symmetric intervals whose common ends are \emph{grazes} of the two vertices $O$ and $A$.

\section{The polygon and the step calculus}\label{sec:polygon}

\subsection{\texorpdfstring{The polygon $P$}{The polygon P}}
Unfold $T$ only across $H$ and $L_2$. Section~\ref{sec:setting} used the frame of \cite{BN}, with $R$ at the origin; here,
so that $P$ is centred, put $O$ at the origin with $L_2$ along the positive real axis; then the copies $T_j$
of $T$ fill the sectors $[j\alpha, (j+1)\alpha]$ of the universal cover of $\mathbb{C} \setminus \{0\}$. Put $r :=
\cot\alpha$, let $n_k$ be the unit vector at angle $\varphi_k := 2k\alpha$ and $\tau_k$ the vector $n_k$ turned by $+\pi/2$.
The images of $R$ are the points $R_k = r n_k$, and since $L_1 \perp L_2$, the images of $L_1$ are the segments
\[ S_k := \{ R_k + t \tau_k : |t| \le 1 \}, \qquad k \in \Z, \]
tangent at $R_k$ to the circle of radius $r$ (note $r \tan\alpha = 1$); $S_k$ is the union of the copies of $L_1$ in
$T_{2k-1}$ ($t < 0$) and $T_{2k}$ ($t > 0$), and the endpoints $t = \pm1$ are images of $A$. The union of the $T_j$ is a
locally convex polygon $P$ on the cover, circumscribed about the circle, with sides $S_k$ (Figure~\ref{fig:P}). Billiards in $T$ that reflect off
$H$ and $L_2$ only are straight lines in $P$, so a trajectory of $T$ leaving $L_1$ at height $s$ is the billiard trajectory
of $P$ leaving the point $R_0 + s\tau_0 = (r, s)$ of $S_0$ in the direction $\pi$. It returns perpendicularly to $L_1$
exactly when it hits some side $S_j$ perpendicularly, at an offset $t$ with $0 < |t| < 1$, and then at the height $|t|$.
In $P$ the only singular points are the images of $A$ (the vertices $t = \pm1$) and the centre $O$; a hit at $t = 0$ is a hit
on an image of $R$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.52\textwidth]{fig1.pdf}
\caption{The polygon $P$ in panel $m = 3$ (here $G \approx 0.21$). The copies $T_j$ of $T$ fill the sectors at $O$, and the
sides $S_k$, each made of two copies of $L_1$, are tangent to the circle of radius $r = \cot\alpha$. $P$ lives on the universal
cover: the dashed side $S_6$ is on the next sheet, near $S_0$. The trajectory leaving $L_1$ horizontally at height $s$ hits
$S_3$, then $S_6$ perpendicularly, so it returns to $L_1$ perpendicularly. The moment $p$ of a chord is its signed distance
from $O$; for the first chord $p = s$. At the first hit, on $S_3$, the offset $t$ is measured from the tangent point $R_3$
and the incidence $\psi$ from the outward normal (Lemma~\ref{lem:reflect}).}
\label{fig:P}
\end{figure}

\subsection{The step calculus}
Along a straight segment with unit direction $e^{i\theta}$ through a point $X$, the \emph{moment} $p := X \times e^{i\theta}$
is constant; $p > 0$ exactly when the polar angle increases along the segment. At a hit on $S_k$ write the direction of
travel as $\theta = \varphi_k + \psi$; the hit comes from inside when $\cos\psi > 0$, and is perpendicular when $\psi = 0$.

\begin{lemma}[One reflection]\label{lem:reflect}
A hit on $S_k$ at offset $t$ with incidence $\psi$ and incoming moment $p$ leaves with direction $\varphi_k + \pi - \psi$
and moment $p'$, where
\[ p' = -p + 2r\sin\psi, \qquad t = \frac{p' - p}{2\cos\psi}. \]
If the next hit is on $S_{k'}$ with incidence $\psi'$, then $\psi + \psi' \equiv \pi - 2(k' - k)\alpha \pmod{2\pi}$.
\end{lemma}

\begin{proof}
In the frame where $n_k = (1, 0)$ and $\tau_k = (0, 1)$, the hit point is $(r, t)$, the incoming direction is
$(\cos\psi, \sin\psi)$ and the outgoing one $(-\cos\psi, \sin\psi)$, so $p = r\sin\psi - t\cos\psi$ and $p' = r\sin\psi +
t\cos\psi$. The last identity is $\psi' = (\varphi_k + \pi - \psi) - \varphi_{k'}$.
\end{proof}

\begin{lemma}[Chord lemma]\label{lem:chord}
Let $X \in S_k$ with $|t_X| < 1$, leaving with direction $\theta'$ and moment $p' \ne 0$. Let $1 \le \Delta \le m$, where
$\alpha < \pi/(2m)$, and put $k' := k + \Delta\,\sgn p'$, $\psi' := \theta' - \varphi_{k'}$. If $\cos\psi' > 0$ and the line
meets the line of $S_{k'}$ at an offset $|t'| < 1$, then the next hit is on $S_{k'}$, at offset $t'$.
\end{lemma}

\begin{proof}
Let $C$ be the (convex) intersection of the inner half-planes of the lines of $S_k, \dots, S_{k'}$. Their normals span the
angle $2\Delta\alpha < \pi$, and over the polar window $W$ between $\varphi_k$ and $\varphi_{k'}$, widened by $\alpha$ at
both ends, $C$ coincides with $P$, since along each ray in $W$ the nearest of these lines is the side owning that angle. The point $X$
lies strictly inside the line of $S_{k'}$: $n_{k'} \cdot X = r\cos 2\Delta\alpha + t_X \sin 2\Delta\alpha < r$, which is
$|t_X| < \tan(\Delta\alpha)/\tan\alpha$, true as $|t_X| < 1 \le \Delta$ and $\Delta\alpha < \pi/2$. With $\cos\psi' > 0$
the intersection point $Y$ with that line is ahead of $X$, and the segment $XY$ lies in $C$ with its interior in the
interior of $C$. Along $XY$ the polar angle moves monotonically, in the sense of $\sgn p'$, by less than $\pi$, so the lift
of $XY$ stays in $W$ and $Y$ is on the side $S_{k'}$ of this sheet; the copy of the window of $S_{k'}$ shifted by $2\pi$
lies outside $W$ since $(\Delta + 1)\alpha < \pi$.
\end{proof}

So a trajectory is determined by its sequence of signed side steps $\Delta_\nu := k_\nu - k_{\nu-1}$ ($k_0 = 0$), and
along it, with $\psi_0 := 0$ and $p_0 := s$ (the moment of the launch),
\begin{equation}\label{eq:recursion}
\psi_\nu + \psi_{\nu-1} \equiv \pi - 2\Delta_\nu\alpha, \qquad p_\nu = -p_{\nu-1} + 2r\sin\psi_\nu, \qquad
t_\nu = \frac{p_\nu - p_{\nu-1}}{2\cos\psi_\nu},
\end{equation}
where $p_\nu$ is the moment after the $\nu$-th hit. Each $p_\nu$ and each $t_\nu$ is affine in $s$ with slope $\pm1$, resp.\
$\pm 1/\cos\psi_\nu$. The sequence of steps is realised on an interval of launch heights as long as, at every hit,
$\cos\psi_\nu > 0$, $|t_\nu| < 1$, and the step taken has the sign of $p_{\nu-1}$; the interval ends where one of these
constraints becomes tight, at a graze of $A$ ($|t_\nu| = 1$) or of $O$ ($p_\nu = 0$).

\begin{lemma}[Time reversal]\label{lem:reversal}
Suppose a step sequence $\Delta_1, \dots, \Delta_n$, $n$ even, has palindromic incidences, $\psi_\nu = \psi_{n - \nu}$ for
$0 \le \nu \le n$ \textup{(}so $\psi_n = 0$: the last hit is perpendicular\textup{)}. Then $c := p_{n-1}(s) + s$ is independent of $s$,
the last hit returns at offset $t_n = -p_{n-1}(s) = s - c$, $p_{n-1-\nu}(c - s) = p_\nu(s)$ for $0 \le \nu \le n - 1$, and
$t_{n - \nu}(c - s) = -t_\nu(s)$ for $1 \le \nu \le n-1$.
In particular the sequence is realised on an interval symmetric about $c/2$ as soon as the constraints of the hits
$\nu \le n/2$ and $0 < |s - c| < 1$ hold on it.
\end{lemma}

\begin{proof}
Since $p_0 = s$ and each step of \eqref{eq:recursion} changes the sign of the slope, $p_{n-1}(s) = -s + c$ with $c$
constant. Put $p'_\nu(s) := p_{n-1-\nu}(c - s)$. Then $p'_0(s) = s$, and by \eqref{eq:recursion} at hit $n - \nu$ and
palindromy, $p'_{\nu-1} = -p'_\nu + 2r\sin\psi_\nu$: $p'$ satisfies the same recursion, so $p' = p$. Hence $t_n =
(p_n - p_{n-1})/2 = -p_{n-1}(s) = s - c$, and $t_{n-\nu}(c - s) = (p_{\nu-1}(s) - p_\nu(s))/(2\cos\psi_\nu) = -t_\nu(s)$.
The offset and incidence constraints of hit $n - \nu$ at $c - s$ are therefore those of hit $\nu$ at $s$; since
$p_{n-\nu}(c - s) = p_{\nu-1}(s)$ and $\Delta_{n+1-\nu} = \Delta_\nu$ \textup{(}by \eqref{eq:recursion} at hits $\nu$ and
$n + 1 - \nu$, palindromic incidences give $2(\Delta_{n+1-\nu} - \Delta_\nu)\alpha \in 2\pi\Z$, so the steps are palindromic
too, as $\alpha/\pi \notin \Q$\textup{)}, the sign constraint of hit $n + 1 - \nu$ at $c - s$
is that of hit $\nu$ at $s$.
\end{proof}

\subsection*{How a partition is assembled}
By Proposition~\ref{prop:fans} a finite partition is a tiling of $(0, 1)$ by fans, and by Lemma~\ref{lem:reversal} a fan
realised by a step sequence with palindromic incidences is symmetric about $c/2$: once one end $s$ of it is known, the other
is $c - s$. Two neighbouring fans whose step sequences agree up to hit $\nu - 1$ and part at hit $\nu$ meet at a single
graze, a zero of a constraint that both share: either their steps at hit $\nu$ have the same sign and sizes differing by
one, and the common end is a vertex, an $A$-graze $t_\nu = \pm 1$, or they have opposite signs, and the common end is an
$O$-graze $p_{\nu-1} = 0$. Such a junction is the same point seen from either side, for every $\alpha$. So a stack of fans
closes up when, going up from $s = 0$, the reversal image $c - s$ of each fan's lower end is the graze at which the next fan
begins, and the last upper end is $s = 1$. In each family of Section~\ref{sec:families} all of these coincidences but one
hold identically in $\alpha$, by an identity of the family's closed forms; the remaining one is an $A$--$O$ coincidence, and
it is the defining equation. Which coincidence remains depends on the
order of assembly (Remark~\ref{rem:W} reads the (ST) point at $j = 2$ at the junction of its two fans, Section~\ref{sec:ST} at
$s = 0$); its type does not, and that is no accident: by Lemma~\ref{lem:parity} below an $A$--$O$ coincidence forces $\sigma$ to be a
unit, so it never holds identically in $\alpha$, while coincidences of two $A$-grazes or of two $O$-grazes can; and by
Theorem~B every finite partition has one. Figure~\ref{fig:tiling} shows the three
families of Section~\ref{sec:families} this way.

\begin{figure}[ht]
\centering
\includegraphics[width=0.72\textwidth]{fig_tiling.pdf}
\caption{Finite partitions as tilings of $L_1$, at the roots of \eqref{eq:F} with $J = 3$, $m = 3$, of \eqref{eq:ST} with
$j = 3$, $m = 5$, and of \eqref{eq:W} with $m = 4$. Each fan is drawn as its two beams (dark, light), split at its centre
(dot), where the trajectory hits an image of $R$. Junctions are labelled by the vertex grazed there, $O$ in (F) and $A$ in
(ST); in red, the $A$--$O$ coincidence at which the defining equation is read; by time reversal the same equation holds at
the other end of the same fan.}
\label{fig:tiling}
\end{figure}

\subsection*{The remaining junction forces a unit}
The arithmetic of a graze is simple. In the coordinates of Section~\ref{sec:setting} ($R = 0$, $A = i$, $O = -\cot\alpha$,
$u = e^{2i\alpha}$), let $\Gamma$ be the group of affine isometries of $\mathbb{C}$ generated by the reflections in the side lines of $T$,
$r_{L_1}(z) = -\bar z$, $r_{L_2}(z) = \bar z$, $r_H(z) = u \bar z + i(1 + u)$ \cite[Sect.~4]{BN}.

\begin{lemma}[Parity {\cite[Prop.~4.2(1)]{BN}}]\label{lem:parity}
Let $w$ be a word in $r_{L_1}, r_{L_2}, r_H$, and let $\#_2(w)$ be the number of letters $r_{L_2}$. Then
$\operatorname{Im} w(A) = f_w(\sigma)$ and $\operatorname{Im} w(O) = \sigma g_w(\sigma)$ with polynomials $f_w, g_w \in \Z[X]$ and
$f_w(0) = (-1)^{\#_2(w)}$. Consequently, if an image of $A$ and an image of $O$ under $\Gamma$ have the same height, then
$\sigma$ is a unit of $\Z[\sigma]$.
\end{lemma}

We include the short proof.

\begin{proof}
Every side of $T$ contains $A$ or $O$, so adjacent copies of $T$ share an image of $A$ or of $O$, and inside a copy $gT$
the points $gA$ and $gO$ differ by the image of the hypotenuse vector $O - A = -e^{i\alpha}/\sin\alpha$ under the linear
part of $g$, which is $\pm u^k$ or $\pm u^k$ composed with conjugation. So every image of $A$ or $O$ is reached from $A$ by
a chain of such vectors, each of height $\pm \sin((2k+1)\alpha)/\sin\alpha = \pm U_{2k}(\cos\alpha)$, a polynomial in
$\sigma$ with integer coefficients. For a fixed word the resulting identity is a polynomial identity in $\sigma$, valid for
every real $\alpha$; at $\alpha = \pi/2$ ($\sigma = 0$) the vertex $O$ coincides with $R$, the reflections act as $(x, y)
\mapsto (\pm x, \pm y)$, so $w(A)$ is at height $(-1)^{\#_2(w)}$ and every image of $O$ at height $0$. If $\operatorname{Im}
w(A) = \operatorname{Im} w'(O)$, then $E := f_w - X g_{w'}$ has $E(\sigma) = 0$ and $E(0) = \pm 1$, so $\sigma$ divides
$1$ in $\Z[\sigma]$.
\end{proof}

Every finite partition at an irrational angle has such a coincidence, at an end of one of its fans: this is Theorem~B, which
we prove in the following form. Let $\alpha/\pi \notin \Q$ and $n(\alpha) < \infty$, with fans $(b_{k-1}, b_k)$, $1 \le k \le
N$, as in Proposition~\ref{prop:fans}. Then for some $k$ there are $g, g' \in \Gamma$ with $\operatorname{Im} g(A) =
\operatorname{Im} g'(O) = b_{k-1}$, and the limit, as $s \downarrow b_{k-1}$, of the unfolded trajectories from the heights $s
\in (b_{k-1}, c_k/2)$ is the horizontal line through $g(A)$ and $g'(O)$; Lemma~\ref{lem:parity} then gives the unit.

\begin{proof}[Proof of Theorem~B]
A step sequence is realised at $s$ when, at every hit $\nu \le n$, $\cos\psi_\nu > 0$, $|t_\nu| < 1$ and the next step has
the sign of $p_\nu$; with $t_0 := s$ and $p_0 = s$ the launch is included. This holds at every angle, not only under the
hypotheses of Lemma~\ref{lem:chord}: as $s$ varies, the sequence of sides hit can change only where a hit passes an image of
$A$ or a chord passes through $O$, the only singular points of $P$. Since $\cos\psi_\nu$ does not depend on $s$, a
constraint that becomes tight at an end of an interval of realisation is an \emph{$A$-constraint} $|t_\nu| = 1$ (the
trajectory reaches a vertex of $P$, an image of $A$) or an \emph{$O$-constraint} $p_\nu = 0$ (the chord after hit $\nu$
passes through $O$).

\emph{One sequence per fan.} The trajectory from the centre $c_k/2$ of a fan runs into an image of $R$ and retraces itself
(Proposition~\ref{prop:fans}), so up to its return it meets no image of $A$ and does not pass through $O$. Its hit on the
image of $R$, hit $\nu_0$ say, has $t_{\nu_0} = 0$ and is not perpendicular: by Lemma~\ref{lem:reflect}, $t = \psi = 0$ would
give $p = -t = 0$, a chord through $O$. So nearby launches follow its steps, and the step sequence is the same on the whole
fan. In $P$ the second half of the central trajectory is the mirror image of its reversed first half in the line through $O$
and the image of $R$ hit at $\nu_0$; hence $\Delta_{\nu_0 + i} = \Delta_{\nu_0 + 1 - i}$, $\psi_{\nu_0 + i} = \psi_{\nu_0 - i}$
and $n = 2\nu_0$. These depend on the steps only, so Lemma~\ref{lem:reversal} applies on the fan, with $c = c_k$.

\emph{Types.} Let $T^-_k, T^+_k \subseteq \{A, O\}$ be the types of the constraints tight at $b_{k-1}$ and at $b_k$. The map
$s \mapsto c_k - s$ exchanges the two ends, and by Lemma~\ref{lem:reversal} it carries $t_\nu$ to $-t_{n-\nu}$ and $p_\nu$ to
$p_{n-1-\nu}$ (for $\nu = 0, n$: $t_0 = s$, $t_n = s - c_k$); so $T^-_k = T^+_k =: T_k$.

\emph{Junctions.} Let $0 < k < N$. The trajectory from $b_k$ meets an image of $A$, or passes through $O$, at or before hit
$n$ of the sequence of the $k$-th fan: otherwise launches near $b_k$ from both neighbouring fans would follow its steps
through hit $n$ and return perpendicularly there ($\psi_n = 0$ depends on the steps only) with the same affine offset $t_n$,
while their return heights are $c_k - s$ and $c_{k+1} - s$, and $c_k \ne c_{k+1}$. Up to the first such point $V$, launches
near $b_k$ from both fans follow the trajectory from $b_k$, so a constraint of the type of $V$ is tight at $b_k$ in both
sequences: $T_k \cap T_{k+1} \ne \emptyset$.

\emph{Ends.} The constraint $p_0 = s > 0$ is tight at $s = 0$, so $O \in T_1$; $t_0 = s < 1$ is tight at $s = 1$, so $A \in
T_N$. If every $T_k$ were a single type, the junctions would make them all equal, and $\{O\} = T_1 = T_N = \{A\}$. So $T_k =
\{A, O\}$ for some $k$: at $b_{k-1}$ an $A$-constraint and an $O$-constraint of the $k$-th fan are tight.

\emph{Heights.} On the beam $(b_{k-1}, c_k/2)$ the sequence of sides hit is constant, so unfolding $T$ along the trajectory
from $is$, in the frame of Section~\ref{sec:setting}, gives a fixed chain of copies of $T$ under $\Gamma$, through which the
trajectory is the line $\operatorname{Im} z = s$. As $s \downarrow b_{k-1}$, the tight $A$-constraint makes this line pass
through a vertex $g(A)$ of the chain and the tight $O$-constraint through a vertex $g'(O)$, so $\operatorname{Im} g(A) =
\operatorname{Im} g'(O) = b_{k-1}$, and Lemma~\ref{lem:parity} gives the unit.
\end{proof}

\begin{remark}
Theorem~B does not say that this coincidence is the only condition that fails to hold identically; in every finite
partition we have tested it is (Section~\ref{sec:open}), and that only one fan has both types is
Proposition~\ref{prop:onemixed} below. In
Theorem~A the fan carrying it is the top fan of (F) and the bottom fan of (ST); assembling from $s = 0$ upward, the equation is
met at that fan's far end ($b_J = 1$, resp.\ $\eta_j = 0$), and by Lemma~\ref{lem:reversal} the same equation holds at its
other end. A coincidence between $A$
and $R$, or between images of $A$ of opposite parity, only forces $\sigma \mid 2$ (an image of $R = A - i$ has
$2\operatorname{Im} w(R) \in \Z[\sigma]$, vanishing at $\sigma = 0$ where $R = O$, and $f_w(0) - f_{w'}(0) = \pm 2$ at
opposite parities; \cite[Prop.~4.2(2)]{BN}); the remaining coincidences force nothing.
\end{remark}

\begin{proposition}[One mixed fan]\label{prop:onemixed}
Let $\alpha/\pi \notin \Q$ and $n(\alpha) < \infty$, with fans $(b_{j-1}, b_j)$, $1 \le j \le N$, and types $T_j$ as in the
proof of Theorem~B. Then exactly one $k$ has $T_k = \{A, O\}$; $T_j = \{O\}$ for $j < k$ and $T_j = \{A\}$ for $j > k$.
Moreover, on the limit, as $s \downarrow b_{k-1}$, of the trajectories from the heights $s$ of the $k$-th fan, every passage
through the vertex $O$ precedes every passage through the vertex $A$.
\end{proposition}

So the coincidence of Theorem~B occurs at exactly one fan, and on its limit trajectory exactly one segment runs from $O$ to $A$.
The proof is planarity on the folded surface of \cite{BN}.

\begin{proof}
\emph{The surface.} Let $D_\infty$ be the folded surface of \cite[\S2]{BN}: the quotient of the unfolding of $T$ by the
symmetries that preserve the horizontal line field. All images of $O$ are one point of it, as are all images of $A$; with
these two points deleted it is a closed half-plane with boundary $\bar\Lambda \cup L_2(T_0)$, where $\bar\Lambda$ is the copy
of $L_1$ in the base triangle $T_0$, and its only interior singularities are the poles, cone points of angle $\pi$ at the
images of $R$ \cite[Lemma~2.2]{BN}. The half-plane is a chain of closed strips, $T_0$ and the lunes, each running from $A$ to
$O$ and glued to the next along $H$ with $A$ to $A$ \cite[proof of Lemma~2.2]{BN}; so it is $\R \times [0, \infty)$ with $A$
at $x = -\infty$, $O$ at $x = +\infty$ and $\bar\Lambda \cup L_2(T_0)$ on the bottom line. Replace $A$ and $O$ by their
half-lines of directions, starting at $\bar\Lambda$, resp.\ $L_2(T_0)$ (polar coordinates of radius less than $|RA|$, resp.\
$|RO|$, uniform over all copies), and add one point at the top: the result $\bar D$ is a closed disc whose boundary circle $C$
runs along $\bar\Lambda$ from $R$ to $A$, through the directions at $A$, the top point and the directions at $O$, and back along
$L_2(T_0)$ from $O$ to $R$. The trajectory from the height $s$ of $L_1$ is the horizontal leaf $\ell_s$ from the point $s$ of
$\bar\Lambda$, and for $s$ in the beam $(b_{j-1}, c_j/2)$, $\ell_s$ ends at $c_j - s$ and bounds, together with the segment of
$\bar\Lambda$ between $s$ and $c_j - s$, a closed disc $\Delta_s$ containing exactly one pole \cite[proof of Prop.~3.2]{BN}; the
discs are nested, $\Delta_s \subset \Delta_{s'}$ for $b_{j-1} < s' < s < c_j/2$.

\emph{The limit leaf.} As $s \downarrow b_{j-1}$, $\ell_s$ converges, as in the step \emph{Heights} of the proof of Theorem~B
(whose argument applies to every fan), to a path $\gamma_j$ from $b_{j-1}$ to $c_j - b_{j-1} = b_j$, made of horizontal segments
joined at its passages through $O$ and $A$. Since $\ell_{c_j - s}$ is $\ell_s$ reversed, $\gamma_j$ is also the limit as $s
\uparrow b_j$, reversed. Each passage makes a constraint of its type tight at $b_{j-1}$, and each tight constraint comes from a
passage, counting for $j = N$ the end $b_N = A$ as a passage through $A$ (the tight constraint $t_n = -1$ at $b_{N-1}$); so the
passages are finitely many and $T_j$ is the set of vertices that $\gamma_j$ passes through. At each passage the nearby leaves
sweep a sector of angle $\pi$ at that vertex, an arc of $C$ (at the end $b_N = A$ a sector of angle $\pi/2$, adjoining
$\bar\Lambda$). The path $\gamma_j$ meets $\partial D_\infty$ only at its ends: a leaf arriving at $\bar\Lambda$ ends there, so a
regular point of $\bar\Lambda$ on $\gamma_j$ would be the return point of the nearby leaves, which is $c_j - s \to b_j$; and
$L_2(T_0)$ is the horizontal leaf from $O$ to the corner $R$, which a horizontal path reaches only along it, so only $\gamma_1$
meets it, arriving at $b_0 = R$. If $\gamma_j$ runs into a pole $q$, it arrives along the prong of $q$, and not directly from an
end: a prong lands at the centre of a fan, since the leaves on either side of it turn back symmetrically about its landing point,
while $b_{j-1}$ and $b_j$ are ends. So $\gamma_j$ arrives at $q$ from its last vertex $V$ and returns to $V$ along the same
segment, with the leaves on both sides of it. Delete each such excursion $V \to q \to V$: the two sectors at $V$ are adjacent and
merge into one arc of $C$ of angle $2\pi$ and of the type of $V$, and neither the set of types nor their order along $\gamma_j$
changes. Nor does $\gamma_j$ then use a ray at a vertex twice: two sectors sharing an endpoint would mean a connection $\sigma$
traversed in both directions with the leaves on both sides; the part of $\gamma_j$ between the two traversals, with its sectors,
would then be a cross-cut of $\bar D$ separating the arc of $C$ at the end of $\sigma$ from $\bar\Lambda$, while the leaves
$\ell_s$ near $\sigma$ on both sides start on $\bar\Lambda$ and do not cross $\gamma_j$. Hence $U_j := \overline{\bigcup_s
\Delta_s} \subset \bar D$ is a closed disc, bounded by the segment $[b_{j-1}, b_j]$ of $\bar\Lambda$ and $\gamma_j$ with its
sectors, and it meets $C$ in $[b_{j-1}, b_j]$, the sectors at the passages of $\gamma_j$, and, if $j = 1$, $L_2(T_0)$.

\emph{Order.} If a closed disc $U \subset \bar D$ meets $C$ in finitely many disjoint arcs (arcs sharing an endpoint counted as
one), they occur in the same cyclic order along $\partial U$ as along $C$, both oriented as boundaries: each arc of $\partial U$
between two consecutive contacts is a cross-cut of $\bar D$, and $U$ lies on one side of it. Orient $\partial U_j$ along
$\bar\Lambda$ from $b_{j-1}$ to $b_j$, then back along $\gamma_j$. After $b_j$ the circle $C$, oriented the same way, runs along
$\bar\Lambda$ to $A$, through the directions at $A$, the top and the directions at $O$. So along $\gamma_j$ read from $b_j$ every
passage through $A$ precedes every passage through $O$, and read from $b_{j-1}$ every passage through $O$ precedes every passage
through $A$; for $j = k$ this is the last assertion.

\emph{The switch.} For $0 < j < N$ let $\tau_j \in \{A, O\}$ be the vertex that the trajectory from $b_j$ first reaches, the
point $V$ of the step \emph{Junctions} of the proof of Theorem~B, and put $\tau_0 := O$, $\tau_N := A$. Launches near
$b_j$ in either neighbouring fan follow the trajectory from $b_j$ up to $\tau_j$, so $\tau_j$ is the first passage of
$\gamma_j$ read from $b_j$ and of $\gamma_{j+1}$ read from $b_j$; also $\gamma_1$ read from $b_0 = R$ first runs along
$L_2(T_0)$ to $O$, and $b_N = A$. So, read from $b_{j-1}$, the first passage of $\gamma_j$ is $\tau_{j-1}$ and its last is
$\tau_j$, and by
\emph{Order}: if $\tau_{j-1} = A$, every passage is through $A$, so $\tau_j = A$ and $T_j = \{A\}$; if $\tau_j = O$, every
passage is through $O$ and $T_j = \{O\}$; otherwise $\tau_{j-1} = O$, $\tau_j = A$ and $T_j = \{A, O\}$. The sequence
$\tau_0 = O, \tau_1, \dots, \tau_N = A$ therefore never changes from $A$ to $O$, and changes from $O$ to $A$ exactly at the
fans with $T_j = \{A, O\}$; so there is exactly one such fan $k$, and $T_j = \{O\}$ for $j < k$, $T_j = \{A\}$ for $j > k$.
\end{proof}

\section{The families}\label{sec:families}

All three families are shown irrational by comparing the root with a Galois conjugate; for (ST) and
Proposition~\ref{prop:W} this is the following lemma.

\begin{lemma}\label{lem:galois}
Let $E \in \Q[X]$ with $E(4\cos^2 x) > 0$ for $0 < x \le \pi/(2m+1)$. Then no root $\alpha$ of $E(4\cos^2\alpha) = 0$ in
$(\pi/(2m+1), \pi/(2m))$ is a rational multiple of $\pi$.
\end{lemma}

\begin{proof}
If $\alpha = \pi a/q$ in lowest terms, then $q \ge 2m + 1$, and since $4\cos^2\alpha = 2 + 2\cos(2\pi a/q)$, the automorphism
of $\Q(e^{2\pi i/q})$ sending $e^{2\pi ia/q}$ to $e^{2\pi i/q}$ makes $4\cos^2(\pi/q)$ a root of $E$, at $\pi/q \le
\pi/(2m+1)$.
\end{proof}

\subsection{Theorem A(F)}\label{sec:F}
Fix $m \ge 2$, $J \ge 1$, write $\varepsilon := \pi - 2m\alpha$, so that $\alpha = (\pi - \varepsilon)/(2m)$, and put
$\varepsilon^*_J := \pi/(2mJ+1)$. Then $b_i = 2r\sum_{l \le i}\sin(l\varepsilon)$.

\begin{figure}[ht]
\centering
\includegraphics[width=0.5\textwidth]{fig_zigzag.pdf}
\caption{The top fan of Theorem~A(F) with $J = 3$ at $m = 3$, in $P$: from the fan $(b_2, 1)$ on $S_0$ every trajectory hits
$S_3, S_0, S_3$ (out, its incidence growing by $\varepsilon$), then $S_6, S_3, S_6$ (back), the last hit perpendicular; the
dashed side $S_6$ is on the next sheet, near $S_0$. Seven launches, one ($s = 0.8$) highlighted with its hits numbered.}
\label{fig:zigzag}
\end{figure}

\begin{proof}[Proof of Theorem A(F), finiteness]
Figure~\ref{fig:zigzag} shows the fan $i = J = 3$ at $m = 3$.
In the terms of the end of Section~\ref{sec:polygon}: fans $i$ and $i + 1$ share hits $1, \dots, i$ and meet at the
$O$-graze $p_i = 0$ at $s = b_i$; the reversal identity $c_i = b_{i-1} + b_i$ holds for every $\alpha$; and the one
equation is $b_J = 1$, the $O$-graze at the top end of the last fan reaching the vertex $A$.

Let $0 < \varepsilon < \varepsilon^*_J$ and $b_J = 1$. Fix $i \le J$ and $s \in (b_{i-1}, b_i)$. Geometrically, the trajectory zigzags between the nearly antiparallel sides $S_0$
and $S_m$, its incidence growing by $\varepsilon$ at each bounce, until its moment changes sign; it then zigzags back against
the next side, the incidence falling by $\varepsilon$ per bounce, to a perpendicular hit. We claim the trajectory hits the
sides $m, 0, m, 0, \dots$ for $\nu \le i$ (a zigzag), then the sides $2m, m, 2m, \dots$ ($i$ odd) or $-m, 0, -m, \dots$
($i$ even) for $\nu = i+1, \dots, 2i$, the last hit perpendicular.

\emph{Incidences.} By \eqref{eq:recursion} with $2m\alpha = \pi - \varepsilon$, along these sides $\psi_\nu =
(-1)^{\nu+1}h_\nu\varepsilon$ with $h_\nu = \nu$ for $\nu \le i$ and $h_{i+l} = i - l$; in particular $\psi_{2i} = 0$, and
no earlier hit is perpendicular, since $0 < h\varepsilon < \pi/2$ for $1 \le h \le J$. With $q_\nu := (-1)^\nu p_\nu$ the
moment recursion becomes $q_\nu = q_{\nu-1} - 2r\sin(h_\nu\varepsilon)$, $q_0 = s$, so
\[ q_\nu = s - b_\nu \ (\nu \le i), \qquad q_{i+l} = s - b_i - b_{i-1} + b_{i-l-1}\ (0 \le l \le i-1). \]

\emph{The steps.} By Lemma~\ref{lem:chord} with $\Delta = m$ the next side is $k_\nu + m\,\sgn p_\nu$. On the zigzag the
direction alternates as long as $q_\nu > 0$, which holds for $\nu < i$ since $s > b_{i-1} \ge b_\nu$; at $\nu = i$,
$q_i = s - b_i < 0$ turns it. On the way back the sign is kept as long as $q_\nu < 0$, and $q_{i+l} \le s - b_i < 0$.
The last hit is perpendicular at offset $t_{2i} = s - b_i - b_{i-1}$, i.e.\ at height $b_{i-1} + b_i - s$.

\emph{The hypotheses of Lemma~\ref{lem:chord}.} First, $\cos\psi_\nu > 0$ as $J\varepsilon < J\pi/(2mJ + 1) < \pi/(2m)
\le \pi/4$. For the offsets, \eqref{eq:recursion} gives $|t_\nu| = |q_\nu + q_{\nu-1}|/(2\cos\psi_\nu)$, and:
for $\nu < i$, $0 < 2s - b_\nu - b_{\nu-1} < 2 - b_\nu - b_{\nu-1}$; for $\nu = i + l$, $1 \le l \le i-1$ (with $h := i -
l$), both $q$'s are negative and $|q_\nu| + |q_{\nu-1}| < 2 - b_h - b_{h-1}$; both cases close by the identity
\[ b_h + b_{h-1} = 4r\cot(\varepsilon/2)\sin^2(h\varepsilon/2) > 4\sin^2(h\varepsilon/2) = 2 - 2\cos(h\varepsilon), \]
which uses $\cot\alpha\cot(\varepsilon/2) > 1$, i.e.\ $\alpha + \varepsilon/2 = \pi/(2m) + (m-1)\varepsilon/(2m) < \pi/2$. At the turn $\nu = i$,
$|2s - b_i - b_{i-1}| < b_i - b_{i-1} = 2r\sin(i\varepsilon)$, so $|t_i| < r\tan(i\varepsilon) \le \cot\alpha\tan(J\varepsilon)
< 1$, which is exactly $J\varepsilon < \alpha$, i.e.\ $\varepsilon < \varepsilon^*_J$. The last hit has $|t_{2i}| \in (b_{i-1}, b_i)
\subset (0, 1)$.

\emph{Grazes.} On $(b_{i-1}, b_i)$ no moment vanishes and no offset reaches $\pm1$, so no vertex is grazed; the only zero
of an offset is $t_i = 0$ at the centre $(b_{i-1} + b_i)/2$, a hit on an image of $R$, which splits the fan into its two
beams. At $s = b_i$ the leg after hit $i$ runs into $O$. Counting the sector lines crossed between consecutive hits gives
$2i(2m-1) + 1$ reflections in $H$ or $L_2$ and $2i$ in $L_1$, i.e.\ $4mi + 1$ in all. So the $J$ fans $(b_{i-1}, b_i)$ tile
$(0, 1)$ and $n(\alpha) = 2J$.

The window is exact for this partition: the $J$-th fan needs $\cos\psi_J > 0$ and $|t_J| < 1$ on it, and $|t_J| =
|2s - b_J - b_{J-1}|/(2\cos J\varepsilon)$ tends to $r\tan(J\varepsilon)$ at both of its ends, so it forces $J\varepsilon <
\pi/2$ and $r\tan(J\varepsilon) \le 1$, i.e.\ $J\varepsilon \le \alpha$. At the roots of \eqref{eq:F} below the window
(Remark~\ref{rem:Firr}) the leg is not tiled by these fans.
\end{proof}

\begin{proof}[Proof of Theorem A(F), the equation and the root]
Summing,
\[ b_i = r\,\frac{\cos(\varepsilon/2) - \cos((2i+1)\varepsilon/2)}{\sin(\varepsilon/2)}. \]
Since $r\cos(\varepsilon/2) - \sin(\varepsilon/2) = \cos(\alpha +
\varepsilon/2)/\sin\alpha = \sin((m-1)\alpha)/\sin\alpha$ and $\cos((2J+1)\varepsilon/2) = (-1)^J\sin((2J+1)m\alpha)$, the
condition $b_J = 1$ is \eqref{eq:F}. On $(0, \varepsilon^*_J]$ the function $\varepsilon \mapsto b_J$ is strictly increasing
($r = \cot\alpha$ grows as $\alpha$ falls, and each $\sin(l\varepsilon)$ grows), tends to $0$ as $\varepsilon \to 0^+$, and
$b_J(\varepsilon^*_J) > 1$: from $\sin x \ge (2\sqrt2/\pi)x$ on $[0, \pi/4]$, $b_J(\varepsilon^*_J) \ge 2\sqrt2\,r\,J(J+1)/(2mJ+1) \ge 4\sqrt2\,r/(2m+1)$,
which exceeds $1$ at $m = 2$ since $r \ge 1$, and for $m \ge 3$ since $r \ge \cot(\pi/(2m)) \ge 2m/\pi - \pi/(4m)$. So
\eqref{eq:F} has exactly one root with $0 < \varepsilon < \varepsilon^*_J$.
\end{proof}

The irrationality in Theorem~A(F) is the following lemma. Lemma~\ref{lem:galois} does not apply: \eqref{eq:F} has roots
below its window in the panel (Remark~\ref{rem:Firr}), and the proof sharpens the comparison.

\begin{lemma}\label{lem:Firr}
The root of \eqref{eq:F} in $0 < \varepsilon < \varepsilon^*_J$ is an irrational multiple of $\pi$.
\end{lemma}

\begin{proof}
Put $\Psi(X) := 2\cos X\sum_{l=1}^J \sin\bigl(l(\pi - 2mX)\bigr) - \sin X$; as $\varepsilon = \pi - 2m\alpha$, $\Psi(\alpha) =
\sin\alpha\,(b_J - 1) = 0$. Suppose $\alpha = \pi a/q$ in lowest terms, $a, q > 0$. Then $q - 2ma = q\varepsilon/\pi$ is a positive integer,
and $\varepsilon < \varepsilon^*_J$ reads $(q - 2ma)(2mJ + 1) < q$, i.e.\ $a > J(q - 2ma) \ge J$; so $a \ge J + 1$ and
\[ q = 2ma + (q - 2ma) \ge 2m(J+1) + 1. \]
Next, $2i\,\Psi(X) = \widehat\Psi(e^{iX})$ for a Laurent polynomial $\widehat\Psi$ with integer coefficients, and $e^{i\alpha}$ is a primitive $N$-th
root of unity, $N = 2q$ for odd $a$ and $N = q$ for even $a$. As the cyclotomic polynomial $\Phi_N$ is irreducible, $\widehat\Psi$ vanishes at every primitive $N$-th root of unity, among
them $e^{i\pi/q}$ if $N = 2q$ and $e^{i(\pi - \pi/q)}$ if $N = q$ (then $q$ is odd and $(q - 1)/2$ is prime to $q$). Since
$\sin(l(\pi + v)) = -\sin(l(\pi - v))$, $\Psi(\pi - X) = \Psi(X)$; so in both cases $\Psi(\pi/q) = 0$, with $0 < \pi/q <
\pi/(2m(J+1))$.

This is impossible: $\Psi$ has no zero on $0 < X < \pi/(2m(J+1))$. Put $v := 2mX \in (0, \pi/(J+1))$. Summing the alternating
series,
\[ \sum_{l \le J} \sin\bigl(l(\pi - v)\bigr) = \begin{cases} -\cos\frac{(J+1)v}2\,\sin\frac{Jv}2 \big/ \cos\frac v2 & (J \text{ even}), \\[2pt]
\phantom{-}\sin\frac{(J+1)v}2\,\cos\frac{Jv}2 \big/ \cos\frac v2 & (J \text{ odd}). \end{cases} \]
For even $J$ every factor is positive, so the sum is negative and $\Psi(X) < 0$. For odd $J$, $\sin((J+1)v/2) \ge (J+1)v/\pi$
and $\cos(Jv/2) > \sin(\pi/(2J+2)) \ge 1/(J+1)$, so the sum exceeds $v/\pi = 2mX/\pi$, and $\Psi(X) > \cos X\,(4mX/\pi - \tan X)
> 0$, since $\tan X \le 4X/\pi$ on $[0, \pi/4]$ and $m \ge 2$.
\end{proof}

\begin{remark}\label{rem:Firr}
Both refinements matter. The bound on $q$ is attained, by $\pi(J+1)/(2m(J+1)+1)$, which lies in the window. Without the
symmetry the conjugate is only $2\pi/q$, and $\Psi$ takes both signs on those points at every $(m, J)$ we checked ($m, J \le
24$). For even $J$, $\Psi$ has a zero less than $9\%$ above $\pi/(2m(J+1))$ (numerically, $m, J \le 24$), so a bound $q \ge 2mJ +
2$ would not do.
\end{remark}

\subsection{Theorem A(ST)}\label{sec:ST}
Fix $j \ge 1$ and $m \ge \max(2, j+1)$, let $\alpha \in (\pi/(2m+1), \pi/(2m))$, and put $\varepsilon := \pi - 2m\alpha \in
(0, \alpha)$, $\chi := 4\cos\alpha/\sin^2\alpha$. For $1 \le d \le m$ let
\[ E_d := (m, m-1, \dots, d+1, d, d, d+1, \dots, m-1, m) \]
be the step sequence that descends by one from $m$ to $d$, repeats that step, and climbs back: $2(m - d + 1)$ hits, the
repeated step taken at hits $h$ and $h + 1$, $h := m - d + 1$. For $1 \le i \le j$ let $F_i := E_{m-2i+2}$ if $2i - 1 \le m$,
with $h = 2i - 1$, and $F_i := E_{2i-m-1}$ if $2i - 1 > m$, with $h = 2(m - i + 1)$ (the staircase folded); call $h = h_i$ the
\emph{centre hit} of $F_i$. In both cases $h_i \le m$.

\emph{The universal descent.} The steps $\Delta_\nu = m - \nu + 1$ give, by \eqref{eq:recursion}, $\psi_{2k} = 2k\alpha$ and
$\psi_{2k+1} = \varepsilon + 2k\alpha$, and $p_\nu = (-1)^\nu (s - \Sigma_\nu)$ with the alternating sums
\begin{gather*} \Sigma_{2k} = -\chi\sin(k\alpha)\cos(k\alpha + \varepsilon/2)\sin(\alpha - \varepsilon/2) \le 0, \\ \Sigma_{2k+1} =
\chi\sin((k+1)\alpha)\cos(k\alpha + \varepsilon/2)\sin(\varepsilon/2) \end{gather*}
(the moment recursion gives $\Sigma_\nu = 2r\sum_{l \le \nu}(-1)^{l+1}\sin\psi_l$, and the closed forms sum the two arithmetic
progressions $\psi_{2k}$, $\psi_{2k+1}$); the offsets are $t_\nu = (-1)^\nu (s - M_\nu)/\cos\psi_\nu$ with $M_\nu := (\Sigma_\nu + \Sigma_{\nu-1})/2$. The height at which
$t_{2k} = 1$ is $M_{2k} + \cos 2k\alpha$, and it is the $\eta_k$ of Theorem~A:
\begin{gather*} \eta_{k-1} - \eta_k = \frac{2}{\sin\alpha}\bigl[\sin((2k-1)\alpha) - \cos\alpha\,\sin(\varepsilon +
(2k-2)\alpha)\bigr], \\ \eta_k = 1 - \frac{2}{\sin^2\alpha}\bigl[\sin^2(k\alpha) - \cos\alpha\sin(k\alpha)\sin(\varepsilon +
(k-1)\alpha)\bigr], \end{gather*}
and comparing with \eqref{eq:ST}, $\Theta_j(\alpha) = 0$ if and only if $\eta_j = 0$. We use these closed forms formally, for
all $\nu \le 2m$ and $k \le m$, whether or not the steps are realised.

\begin{lemma}\label{lem:eta}
\begin{enumerate}
\item[(a)] \textup{(Mirror.)} $\psi_{2m+1-\nu} = \pi - \psi_\nu$, $\Sigma_{2m-\nu} = \Sigma_\nu$ and $M_{2m+1-\nu} = M_\nu$; hence
$t_{2m+1-\nu} = t_\nu$ as functions of $s$, $2M_{2k+1} = \eta_k + \eta_{k+1}$, $M_{2k+1} - \cos\psi_{2k+1} = \eta_{m-k}$ and
$2M_{2k} = \eta_{m-k} + \eta_{m-k+1}$.
\item[(b)] $\eta_m = \sin(\varepsilon - \alpha)/\sin\alpha < 0$.
\item[(c)] The differences $\eta_{k-1} - \eta_k$, $1 \le k \le m$, are positive and then, from some $k$ on, non-positive.
\item[(d)] If $j < m$ and $\eta_j = 0$, then $1 = \eta_0 > \eta_1 > \dots > \eta_j = 0$, and $\eta_l < 0$ for $j < l \le m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psi_{2k+1} = \varepsilon + 2k\alpha = \pi - 2(m-k)\alpha = \pi - \psi_{2(m-k)}$. So $\sin\psi_{2m+1-l} = \sin\psi_l$, and
pairing $l$ with $2m + 1 - l$ in $\Sigma_\nu = 2r\sum_{l \le \nu}(-1)^{l+1}\sin\psi_l$ gives $\Sigma_{2m} = 0$ and then
$\Sigma_{2m-\nu} = \Sigma_\nu$, whence $M_{2m+1-\nu} = M_\nu$; with $\cos\psi_{2m+1-\nu} = -\cos\psi_\nu$ this gives $t_{2m+1-\nu}
= t_\nu$. Next, $\eta_k + \eta_{k+1} = M_{2k} + M_{2k+2} + \cos 2k\alpha + \cos(2k+2)\alpha$; writing $\Sigma_{2k-1} =
\Sigma_{2k} + 2r\sin 2k\alpha$ and $\Sigma_{2k+2} = \Sigma_{2k+1} - 2r\sin(2k+2)\alpha$, the sines contribute $-2\cos\alpha
\cos((2k+1)\alpha)$ and the cosines $+2\cos\alpha\cos((2k+1)\alpha)$, so $\eta_k + \eta_{k+1} = \Sigma_{2k} + \Sigma_{2k+1} =
2M_{2k+1}$. Finally $M_{2k+1} - \cos\psi_{2k+1} = M_{2(m-k)} + \cos\psi_{2(m-k)} = \eta_{m-k}$ and $M_{2k} = M_{2(m-k)+1}$.
(b) $\eta_m = M_{2m} + \cos 2m\alpha = M_1 - \cos\varepsilon = r\sin\varepsilon - \cos\varepsilon$, negative as $\varepsilon <
\alpha$. (c) With $x_k := (2k - 1)\alpha$ and $\delta := \alpha - \varepsilon \in (0, \alpha)$, the closed form above reads
$\eta_{k-1} - \eta_k = (2/\sin\alpha)\operatorname{Im}\bigl(e^{ix_k}(1 - \cos\alpha\,e^{-i\delta})\bigr) = (2\varrho/\sin\alpha)
\sin(x_k + \phi)$, where $\varrho e^{i\phi} := 1 - \cos\alpha\,e^{-i\delta}$ has $\phi \in (0, \pi/2)$. For $1 \le k \le m$
the angle $x_k + \phi$ increases within $(0, 3\pi/2)$, since $(2m - 1)\alpha < \pi$. (d) If $\eta_{k-1} \le \eta_k$ for some
$k \le j$, then by (c) $0 = \eta_j \le \eta_{j+1} \le \dots \le \eta_m$, against (b). So $\eta$ decreases strictly up to $j$,
and for $j < l \le m$ either it is still decreasing, $\eta_l < \eta_j = 0$, or it has turned, $\eta_l \le \eta_m < 0$.
\end{proof}

\emph{Idea.} Every trajectory from the leg starts down the same staircase in $P$: each step is one side shorter than the
last ($m, m-1, m-2, \dots$). On $I_i := (\eta_i, \eta_{i-1})$ the trajectory follows the staircase to the centre hit $h_i$,
repeats the step there and, by time reversal (Lemma~\ref{lem:reversal}), climbs back the same staircase to a perpendicular
hit (Figure~\ref{fig:staircase}). For the upper fans the step is repeated where the next one would pass beyond an image of
$A$ ($t_{2i} > 1$ above $\eta_i$); a lower fan, $2i - 1 > m$, is centred instead at hit $2(m - i + 1)$, the image of hit
$2i - 1$ under the mirror $\nu \mapsto 2m + 1 - \nu$ of Lemma~\ref{lem:eta}(a), which carries $t_{2i}$ to $t_{2m+1-2i}$. So every fan ends at $A$-grazes, glued to its neighbours for every $\alpha$, and the one
condition is that the lowest fan reach the bottom of the leg, $\eta_j = 0$. By Lemma~\ref{lem:eta}(a) every constraint of
every fan is a comparison between terms of $\eta_0, \dots, \eta_m$, and Lemma~\ref{lem:eta}(d) decides them all
(Figure~\ref{fig:eta}).

\begin{figure}[ht]
\centering
\includegraphics[width=0.62\textwidth]{fig_eta.pdf}
\caption{The sequence $\eta_0, \dots, \eta_m$ of Lemma~\ref{lem:eta} at the root of \eqref{eq:ST} with $j = 5$, $m = 8$: it
falls to $\eta_j = 0$, keeps falling, turns, and ends at $\eta_m < 0$. On the right, the fans $I_i = (\eta_i, \eta_{i-1})$;
$I_5$ (red) is folded, $2i - 1 > m$. Every constraint in the proof of Theorem~A(ST) compares two terms of this sequence: a
term $\eta_l$ with $l > j$ lies below $0$, and among $\eta_0, \dots, \eta_j$ a later term lies lower.}
\label{fig:eta}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=0.5\textwidth]{fig_staircase.pdf}
\caption{A fan of Theorem~A(ST): the middle fan $I_2 = (\eta_2, \eta_1)$ at $j = 3$, $m = 5$ (the (ST) panel of
Figure~\ref{fig:tiling}), in $P$. Every trajectory from the fan takes the steps $5, 4, 3$ down the staircase (hits $1$--$3$),
repeats the step $3$ (hit $4$) and climbs back by $4, 5$ (hits $5, 6$), the last hit perpendicular. Nine launches, one
highlighted with its hits numbered.}
\label{fig:staircase}
\end{figure}

\begin{proof}[Proof of Theorem A(ST)]
Let $\alpha$ be a root in the window; by Lemma~\ref{lem:eta}(d), $\eta_k > 0$ for $k < j$ and $\eta_l < 0$ for $j < l \le m$.

\emph{Fans.} Up to its centre hit $h = h_i$, $F_i$ follows the universal descent; it repeats the step $\Delta_h$ at hit
$h + 1$, so $\psi_{h+1} = \psi_{h-1}$ by \eqref{eq:recursion} and, by induction, its incidences are palindromic about $h$,
with $n = 2h$; so Lemma~\ref{lem:reversal} applies. Its centre $c_i/2$ is where $t_h = 0$, i.e.\ $s = M_h$, and by
Lemma~\ref{lem:eta}(a) $2M_h = \eta_{i-1} + \eta_i$ in both cases ($h = 2i - 1$, or $h = 2k$ with $k = m - i + 1$). Hence
$I_i = (\eta_i, \eta_{i-1}) \subset (0, 1)$ is symmetric about $c_i/2$, the perpendicular hit returns at offset $s - c_i \in
(-\eta_{i-1}, -\eta_i) \subset (-1, 0)$, and $F_i$ is realised on $I_i$ as soon as the constraints of its hits $\nu \le h$
hold there. $F_i$ and $F_{i+1}$ part at hit $2i$ if $2i \le m$ and at hit $2m + 1 - 2i$ otherwise, where in both cases $t = 1$
exactly at $s = \eta_i$ (Lemma~\ref{lem:eta}(a)): they meet at an $A$-graze, for every $\alpha$. The lowest end is $\eta_j =
0$, the $A$-graze reaching $s = 0$, whose trajectory runs along $L_2$ into $O$.

\emph{Constraints.} A hit $\nu \le m$ is used before the centre by the fans with $\nu \le h_i$, i.e.\ $\nu \le 2i - 1 \le
2m + 1 - \nu$, which fill the band $(\eta_b, \eta_a)$ with $a := \lceil (\nu + 1)/2 \rceil - 1$ and $b := \min(j, m + 1 -
\lceil \nu/2 \rceil)$; all quantities are affine in $s$, so it suffices to check the ends of the band.
\begin{itemize}
\item incidences and steps: $0 < \psi_\nu \le \max(m\alpha, \varepsilon + (m-1)\alpha) < \pi/2$ for $\nu \le m$, and $1 \le
\Delta_\nu \le m$;
\item moments: $p_{2k} = s - \Sigma_{2k} > 0$, as $\Sigma_{2k} \le 0$ for $2k \le m$; and $p_{2k+1} = \Sigma_{2k+1} - s > 0$ below
$\eta_{k+1}$, as $\Sigma_{2k+1} = \eta_k + \eta_{k+1} - \Sigma_{2k}$ and $\eta_k > 0$ (hit $2k + 2$ is used only if $k + 1 < j$);
\item even $\nu = 2k$: $t_{2k} < 1$ below $\eta_k = \eta_a$ by definition; $t_{2k} > -1$ at $\eta_b$ reads, by
Lemma~\ref{lem:eta}(a), $\eta_b \ge \eta_{m-k} + \eta_{m-k+1} - \eta_k$. If $m - k \ge j$ the right side is negative; otherwise
$b = m + 1 - k$ and it reads $\eta_k \ge \eta_{m-k}$, true as $k \le m - k < j$;
\item odd $\nu = 2k + 1$: $t_{2k+1} > -1$ at $\eta_a = \eta_k$ reads $\eta_{k+1} \ge \eta_{m-k}$, true if $m - k > j$ (the right
side is negative) and otherwise because $k + 1 \le m - k \le j$; $t_{2k+1} < 1$ at $\eta_b$ reads $\eta_b \ge \eta_{m-k}$, with
$\eta_{m-k} < 0$ if $b = j < m - k$ and equality if $b = m - k$.
\end{itemize}
So every constraint holds on every open $I_i$, the intervals $I_j, \dots, I_1$ tile $(0, 1)$ by realised step sequences
ending in a perpendicular hit, and the partition is finite.

\emph{The count.} The word of a trajectory in $T$ is fixed by its steps and the signs of its offsets (a hit on $S_k$ at
offset $t$ lies in $T_{2k}$ or $T_{2k-1}$ as $t > 0$ or $t < 0$), so a fan splits only where an offset vanishes. Before its
centre an offset $t_\nu$ vanishes at $M_\nu$: for $\nu = 2k + 1$ at the centre of $I_{k+1}$, and for $\nu = 2k$ at the centre
of $I_{m-k+1}$ if $m - k + 1 \le j$ and below $0$ otherwise (Lemma~\ref{lem:eta}(a), (d)). A zero inside a fan's own
interval is therefore its centre, and since the $I_i$ are disjoint no offset of $F_i$ vanishes in $I_i$ before the centre; by
Lemma~\ref{lem:reversal}, $s \mapsto c_i - s$ maps $I_i$ to itself and carries the hits after the centre to those before it.
So each fan is two beams, and $n(\alpha) = 2j$.

\emph{The root.} At $\alpha = \pi/(2m)$, where $\varepsilon = 0$, the sum $\sum_{k \le j}(\eta_{k-1} - \eta_k)$ equals
$1 + \sin((2j-1)\alpha)/\sin\alpha$, so $\eta_j < 0$; at $\alpha = \pi/(2m+1)$ ($\varepsilon = \alpha$),
$\eta_j = 1 - \sin^2(j\alpha)/\cos^2(\alpha/2) > 0$ since $(2j+1)\alpha < \pi$. So a root exists.

\emph{Uniqueness.} Put $y := \varepsilon + (j-1)\alpha = \pi - (2m-j+1)\alpha$. Since $2\sin^2(j\alpha) - \sin^2\alpha =
\sin^2(j\alpha) + \sin((j+1)\alpha)\sin((j-1)\alpha)$,
\begin{gather*} \Theta_j(\alpha) = 2\cos\alpha\,\sin(j\alpha)\,\bigl(\sin y - \Lambda(\alpha)\bigr), \\ \Lambda(\alpha) := \frac{1}{2\cos\alpha}
\Bigl(\sin j\alpha + \frac{\sin((j+1)\alpha)\sin((j-1)\alpha)}{\sin j\alpha}\Bigr). \end{gather*}
On the window $y \in ((j-1)\alpha, j\alpha) \subset (0, \pi/2)$ decreases, so $\sin y$ strictly decreases, while $\Lambda$ strictly
increases: $\sin(j\alpha)/\cos\alpha$ does, and with $\omega(u) := u\cot u$, which decreases on $(0, \pi)$ and is non-negative on
$(0, \pi/2]$, the logarithmic derivative of $\sin((j+1)\alpha)\sin((j-1)\alpha)/\sin(j\alpha)$ is $(\omega((j+1)\alpha) +
\omega((j-1)\alpha) - \omega(j\alpha))/\alpha \ge \omega((j+1)\alpha)/\alpha \ge 0$, as $(j+1)\alpha < \pi/2$ for $m \ge j + 1$. So
the root is unique.

\emph{Irrationality.} $\Theta_j(\alpha)/\sin^2\alpha = 1 - 2U_{j-1}(\kappa)^2 + 2\kappa U_{j-1}(\kappa)U_{2m-j}(\kappa)$, $\kappa = \cos\alpha$, is even in
$\kappa$, hence a polynomial in $\sigma$ with rational coefficients. On $(0, \pi/(2m+1)]$, concavity of $\sin$ gives
$\sin((2m-j+1)\alpha) \ge \sin(j\alpha)$ and so $\Theta_j \ge 4\sin^2(\alpha/2)[\cos^2(\alpha/2) - \sin^2(j\alpha)] > 0$, and
Lemma~\ref{lem:galois} applies.
\end{proof}

\begin{remark}\label{rem:ST}
(a) For every $m$, $G = 1/x - m = \varepsilon/(2\alpha)$; as $m \to \infty$, \eqref{eq:ST} reads $2j(2G + j - 1) = 2j^2 - 1 +
O(\alpha^2)$, so $G \to \frac12 - 1/(4j)$. (b) Below the range. At $m = j$, \eqref{eq:ST} has no root in the window, since there $\eta_j = \eta_m
< 0$ by Lemma~\ref{lem:eta}(b). For $m < j$ it can have roots in the window (for instance at $(j, m) = (5, 2)$, $(7, 3)$ and
$(9, 4)$), but at none of them do the intervals $(\eta_i, \eta_{i-1})$ tile $(0, 1)$: the chain $1 = \eta_0 > \dots > \eta_j =
0$ would contain $\eta_m$, which is negative by Lemma~\ref{lem:eta}(b), whose proof does not involve $j$. We do not know
whether $n(\alpha)$ is finite at these angles; at the $18$ such roots with $j \le 12$ a floating-point trace of the leg leaves
unresolved pieces, of total width below $5 \cdot 10^{-6}$.
\end{remark}

\begin{proposition}[A further family]\label{prop:W}
Let $m \ge 3$. The equation
\begin{equation}\label{eq:W}
\sin((2m+1)\alpha) + 3\sin((2m-1)\alpha) + 2\sin((2m-3)\alpha) - 2\sin\alpha - 3\sin 3\alpha = 0
\end{equation}
has exactly one root in $(\pi/(2m+1), \pi/(2m))$. It is an irrational multiple of $\pi$, and $n(\alpha) = 4$
there: with $B := 2\cot\alpha\,\sin(\pi - 2m\alpha)$, the leg is tiled by the fans $(B - 1, 1)$, on which every trajectory
takes the steps $(m, m)$, and $(0, B - 1)$, on which it takes the steps $(m, m-1, (m-2)^4, m-1, m)$.
\end{proposition}

The proof is in Appendix~\ref{app:W}.

\begin{remark}\label{rem:W}
As $m \to \infty$ the root has $G \to \frac14$, but the second fan has width $B - 1 \to 0$: in the limit the partition is
the single fan of (F) at $J = 1$ together with a collapsing fan. With the
step $m - 2$ taken twice instead of four times, the same construction gives the root of \eqref{eq:ST} at $j = 2$.
More generally, with $(m-2)^{2\ell}$ in place of $(m-2)^4$ the two fans glue exactly when the bottom fan's $O$-graze end
meets the top fan's $A$-graze end, $s^* = B - 1$: $\ell = 1$ is Theorem~A(ST) at $j = 2$ and $\ell = 2$ is
Proposition~\ref{prop:W}; what happens for $\ell \ge 3$ is in Section~\ref{sec:open}.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll l}
& $(m, J)$ & $\alpha/\pi$ & minimal polynomial of $\sigma$ & inner fan ends \\ \hline
(F) & $(2, 1)$ & $0.21679762$ & $X^{2} - 2X - 1$ & --- \\
(F) & $(2, 2)$ & $0.23758298$ & $X^{4} - 6X^{3} + 9X^{2} - 2X + 1$ & $0.3361$ \\
(F) & $(2, 3)$ & $0.24358892$ & $X^{6} - 10X^{5} + 35X^{4} - 50X^{3} + 26X^{2} - 4X - 1$ & $0.1676, 0.5016$ \\
(F) & $(3, 2)$ & $0.16172185$ & $X^{6} - 10X^{5} + 36X^{4} - 57X^{3} + 39X^{2} - 9X + 1$ & $0.3343$ \\
(F) & $(4, 3)$ & $0.12364154$ & degree $12$ & $0.1668, 0.5003$ \\
(ST) & $(3, 2)$ & $0.14615437$ & $X^{3} - 3X^{2} - X + 1$ & $0.5254$ \\
(ST) & $(5, 3)$ & $0.09189930$ & $X^{5} - 7X^{4} + 16X^{3} - 16X^{2} + 8X - 1$ & $0.3215, 0.6953$ \\
W & $3$ & $0.15111091$ & $X^{3} - 2X^{2} - 4X + 1$ & $0.1248$ \\
W & $4$ & $0.11684438$ & $X^{4} - 4X^{3} + 2X^{2} - X + 1$ & $0.0587$ \\
\end{tabular}
\caption{Members of the three families: the root, the minimal polynomial of $\sigma$ (it is a unit), and the ends of the
fans other than $0$ and $1$. For (ST) the pair is $(m, j)$ and for W the panel $m$. The row $(2, 1)$ is $\sigma = 1 + \sqrt2$; at
$(m, J) = (4, 3)$ the polynomial has degree $12$.}
\label{tab:examples}
\end{table}

\section{A certified census}\label{sec:census}
At each angle of the grid $x = 2\alpha/\pi \in [0.1, 0.9]$, step $2.5 \cdot 10^{-5}$, we split the leg into pieces of
constant itinerary, up to $5000$ reflections, and took every pair of nearby piece ends of which one is a graze of $A$ and the
other a graze of $O$ as a candidate $A$--$O$ coincidence. We solved its equation for a nearby root and kept the root if both
itineraries are realised there and a floating-point trace of the leg finds $n(\alpha) \le 6$. Each kept point was then
certified exactly: its coincidence polynomial is computed and factored in $\Z[\sigma]$, and its beams are traced exactly (code deposit,
Appendix~\ref{app:computer}).

\begin{table}[ht]
\centering
\begin{tabular}{c|c|cc|cc}
& $n(\alpha) = 2$ & \multicolumn{2}{c|}{$n(\alpha) = 4$} & \multicolumn{2}{c}{$n(\alpha) = 6$} \\
panel $m$ & & $G < \frac12$ & $G > \frac12$ & $G < \frac12$ & $G > \frac12$ \\ \hline
$1$ & $0$ & $40$ & $39$ & $129$ & $141$ \\
$2$ & $0$ & $43$ & $0$ & $122$ & $37$ \\
$3$ & $1$ & $17$ & $0$ & $68$ & $0$ \\
$4$ & $1$ & $9$ & $0$ & $28$ & $0$ \\
$5$ & $0$ & $6$ & $0$ & $24$ & $0$ \\
$6$ & $0$ & $12$ & $0$ & $20$ & $0$ \\
$7$ & $1$ & $7$ & $0$ & $14$ & $0$ \\
$8$ & $1$ & $5$ & $0$ & $11$ & $0$ \\
$9$ & $1$ & $6$ & $0$ & $11$ & $0$ \\ \hline
total & $5$ & $145$ & $39$ & $427$ & $178$
\end{tabular}
\caption{The certified irrational angles of the census, by panel $m$, number of beams $n(\alpha)$ and half-panel ($G <
\frac12$ or $G > \frac12$).}
\label{tab:census}
\end{table}

Table~\ref{tab:census} counts the $794$ certified irrational angles, each once, by panel and half-panel; the grid covers panels
$2$ to $9$ and the part $G > \frac19$ of panel $1$. Every one of them is a unit (\cite[Thm.~1.1]{BN}; Lemma~\ref{lem:parity}
is the local reason) and has an even number of beams (Proposition~\ref{prop:fans}), which are checks on the certificates;
the minimal polynomials of $\sigma$ have degrees from $2$ to $33$. The census also certifies seven rational points, $x =
\frac25, \frac23, \frac45$ and $x = \frac27, \frac47, \frac67, \frac8{15}$, and leaves two candidates uncertified ($x =
0.2446654957$ and $0.6729409541$), which fail in the root isolation, not in the trace.

By Theorem~B every finite partition at an irrational angle has an $A$--$O$ coincidence, so starting from them loses nothing:
the census misses a partition with at most six beams only if its beams do not close within $5000$ reflections or its
coincidence is not caught at a grid point. It is not complete: of the $44$ members of Theorem~A and
Proposition~\ref{prop:W} with $n(\alpha) \le 6$ in its range ($J, j \le 3$, $m \le 9$), it finds $36$ and misses eight
(the roots of \eqref{eq:F} with $J = 1$ at $m = 2, 5, 6$, with $J = 3$ at $m = 3, 5, 8$, of \eqref{eq:ST} with $j = 2$ at $m =
8$, and of \eqref{eq:W} at $m = 5$), and it is not saturated at $n = 6$. Its counts are therefore lower bounds, not counts of
all finite partitions with at most six beams. The $36$ it finds are $13$ roots of \eqref{eq:F} with $J = 2, 3$, five with $J
= 1$ (where \eqref{eq:F} and \eqref{eq:ST} coincide), $12$ roots of \eqref{eq:ST} with $j = 2, 3$ and six of \eqref{eq:W}; the
other $758$ certified irrational angles have shapes that the theorems do not cover.

\emph{Where they lie.} Theorem~A and Proposition~\ref{prop:W} live in $G < \frac12$ of the panels $m \ge 2$; $386$ of the
census's $794$ irrational angles lie outside that range: $349$ in panel $1$ ($\alpha > \pi/4$), $180$ of them in $(\pi/4,
\pi/3)$, the interval of \cite[Lemma~12]{Tro05}, and $37$ with $G > \frac12$ in panel $2$. Above $G = \frac12$ the census
finds angles only in panels $1$ and $2$, none in panels $3$ to $9$; the points known there all have more than six beams. A
second search, over the roots of the height relations $h_v = \frac12$, $h_v + h_w \in \{0, 1\}$ and $h_v - h_w \in \{0, \pm 1\}$ among the images
$R_k = r n_k$ of $R$ and the images of $A$ at polar angles $(2k+1)\alpha$ in the polygon $P$ of Section~\ref{sec:polygon}
($1 \le k \le 20$, resp.\ $0 \le k \le 20$; heights $h = \cot\alpha\,\sin 2k\alpha$, resp.\ $\sin((2k+1)\alpha)/\sin\alpha$),
with no bound on $n(\alpha)$, found, and the same exact trace certifies, finite partitions with $G > \frac12$ in panel $3$
($n(\alpha) = 16$ and $18$, at $G = 0.8035$ and $0.8150$), panel $5$ ($n(\alpha) = 12$, $G = 0.7896$) and panel $10$
($n(\alpha) = 32$, $G = 0.7480$), all at units.

Every point with $n(\alpha) \le 4$ that we could resolve is a stack of palindromic fans, glued at shared vertices except at
one $A$--$O$ coincidence. Every point it finds has at least one $A$--$O$ coincidence (Theorem~B); that every other
condition holds identically is the finding (by a dimension count: in one parameter, two independent conditions hold
together only by accident). Each junction condition equates two vertex heights, which are polynomials in $\sigma$ with
integer coefficients (proof of Lemma~\ref{lem:parity}); it holds identically when their difference is the zero polynomial,
which we test by evaluating the difference at three random points modulo the prime $2^{61} - 1$ (a nonzero polynomial of
degree $d$ vanishes at a random point with probability at most $d/(2^{61} - 1)$). Of the $192$ certified angles with $n(\alpha) \le 4$ (the table's $189$ irrational ones and $x = \frac25, \frac23, \frac45$), six have a single fan (five roots of
\eqref{eq:F} with $J = 1$, and $x = \frac23$); at $184$ of the other $186$ a floating-point trace finds one fan of shape $(m, m)$
and one palindromic fan below or above it, and at the remaining two it resolves the second fan, of width below $0.004$,
only in part. A family is then a \emph{shape}, and its points in successive panels are the roots of one equation.

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{One gluing.} By Theorem~B and Proposition~\ref{prop:onemixed} exactly one fan of every finite partition at an
irrational angle has an $A$-graze and an $O$-graze tight at the same end. In every finite partition we have tested ($826$
certified ones: the census of Section~\ref{sec:census} and $32$ others, among them the four partitions with $G > \frac12$ of
Section~\ref{sec:census}, with up to $32$ beams), every condition that does not hold identically sits at an end of that fan
and is one polynomial up to sign. Is this always so?
\item \emph{Which units are finite?} By \cite[Thm.~1.1]{BN}, $n(\alpha) < \infty$ at an irrational angle forces
$4\cos^2\alpha$ to be a unit, and every irrational point of the census is one. The converse fails numerically: among the
$1371$ irrational angles at which $\sigma$ is a unit with minimal polynomial of degree at most $3$ and coefficients of
absolute value at most $6$ ($0.05 < \sigma < 3.95$), a floating-point trace of the leg finds $n(\alpha) < \infty$ at only
$12$, all certified exactly, and leaves unresolved pieces at every other; see also \cite[Rem.~5.2]{BN}. But no unit angle
is known to have $n(\alpha) = \infty$. Prove that one has. By Theorem~B a finite partition needs, besides the unit, an
image of $A$ and an image of $O$ at a common height in $[0, 1)$, on the limit of realised trajectories at a fan end. Do
these two conditions together characterise the irrational angles with $n(\alpha) < \infty$?
\item \emph{Above $G = \frac12$.} Finite partitions with $G > \frac12$ are known in panels $1$, $2$, $3$, $5$ and $10$
(Section~\ref{sec:census}). Are there such partitions in every panel?
\item \emph{Other shapes.} Among the certified angles with $n(\alpha) \le 4$ almost every one is a fan of shape $(m, m)$ and one
palindromic fan (Section~\ref{sec:census}). Is every such shape a family, with one root in every large panel, as for (F) and
(ST)? Not every natural shape is: with $(m-2)^{2\ell}$, $\ell \ge 3$, in place of $(m-2)^4$ in Proposition~\ref{prop:W}, the gluing
equation $s^* = B - 1$ still has a root in $(\pi/(2m+1), \pi/(2m))$ in every case we checked ($m \le 200$, $3 \le \ell \le 6$),
but there $B < 1$, so the bottom fan $(0, B - 1)$ is empty; to leading order in $1/m$, $B \to 3/(\ell+1)$ (a formal expansion,
not proved).
\item \emph{Accumulation.} Which angles are limits of angles with $n(\alpha) < \infty$? Theorem~A(F) gives every
$\pi/(2m)$, $m \ge 2$.
\end{enumerate}

\appendix
\section{Proof of Proposition~\ref{prop:W}}\label{app:W}

Let $m \ge 3$ and $\alpha \in (\pi/(2m+1), \pi/(2m))$, so $\varepsilon := \pi - 2m\alpha \in (0, \alpha)$, $\alpha < \pi/6$,
$\sigma = 4\cos^2\alpha \in (3, 4)$ and $3\alpha < \pi/2$. With $r = \cot\alpha$ put
\[ B := 2r\sin\varepsilon, \qquad d := 2r\sin(\varepsilon + 2\alpha) = B\cos 2\alpha + \sigma\cos\varepsilon, \qquad \zeta := d -
\sigma, \]
and note $2r\sin 2\alpha = \sigma$ and $\sigma - 2 = 2\cos 2\alpha$.

\emph{Idea.} The top fan $(m, m)$ on $(B - 1, 1)$ is the simplest shape, and its lower end is a graze of $A$ ($t_2 = -1$).
The bottom fan is the palindrome $(m, m-1, (m-2)^4, m-1, m)$ on $(0, s^*)$, whose upper end is a graze of $O$ ($p_7 = 0$).
Equation \eqref{eq:W} says that these two grazes coincide, $s^* = B - 1$. In the terms of the end of
Section~\ref{sec:polygon}, each fan's other end is the reversal image of this one for every $\alpha$ (the top fan's is $1$,
the bottom fan's is $0$), and this junction is the one equation. The main step then checks that every offset of
the bottom fan stays in $(-1, 1)$, which by Lemma~\ref{lem:reversal} needs checking only at $s = 0$.

\emph{The equation.} Let $H := B(1 + 2\cos 2\alpha) - \sigma(3 - 2\cos\varepsilon) + 1$. Using $2\cos\alpha\sin\varepsilon =
\sin((2m+1)\alpha) + \sin((2m-1)\alpha)$, $\sigma\sin\alpha = \sin\alpha + \sin 3\alpha$ and $\cos\varepsilon = -\cos
2m\alpha$, one finds that $\sin\alpha \cdot H$ is the left side of \eqref{eq:W}. By the expression for $d$, $H = B + 1 -
3\sigma + 2d$, so at a root
\begin{equation}\label{eq:Wroot}
2\zeta = \sigma - B - 1, \qquad B = 1 + \frac{4\sigma\sin^2(\varepsilon/2)}{1 + 2\cos 2\alpha},
\end{equation}
the second from $H = 0$ and $\sigma - 1 = 1 + 2\cos 2\alpha$.

\emph{The root.} Put $\Phi := (\sigma(3 - 2\cos\varepsilon) - 1)/(1 + 2\cos 2\alpha)$, so that $H/(1 + 2\cos 2\alpha) = B - \Phi$.
At $\alpha = \pi/(2m)$ ($\varepsilon = 0$), $B - \Phi = -1$. At $\alpha = \pi/(2m+1)$ ($\varepsilon = \alpha$), $B - \Phi = 2\cos\alpha - 1 -
4\sigma\sin^2(\alpha/2)/(1 + 2\cos 2\alpha) > 2\cos\alpha - 1 - 16\sin^2(\alpha/2)/(1 + 2\cos 2\alpha)$, which decreases on
$(0, \pi/7]$ and is positive at $\pi/7$. So a root exists. For $m \ge 4$ it is unique: on the window $\alpha, \varepsilon \le
\pi/8$, and with $d\varepsilon/d\alpha = -2m$,
\begin{gather*} -B' > 4mr\cos\varepsilon \ge 4m\cot\tfrac\pi8\cos\tfrac\pi8 > 8.9\,m, \\ -\Phi' \le \frac{4\sin 2\alpha\,(3 -
2\cos\varepsilon) + 4m\sigma\sin\varepsilon}{1 + 2\cos 2\alpha} < 1.4 + 2.6\,m, \end{gather*}
the second because the numerator of $\Phi$ is positive; so $(B - \Phi)' < 0$. For $m = 3$, \eqref{eq:W} divided by $\sin\alpha$ is
$\sigma^3 - 2\sigma^2 - 4\sigma + 1$, which is increasing on $\sigma \ge 3$, so it has at most one root in the window.

\emph{The top fan.} Let $1 < B < 2\cos\varepsilon$ (shown below) and $s \in (B - 1, 1)$. The steps $(m, m)$ give $\psi =
(\varepsilon, 0)$, $p_1 = B - s > 0$, $t_1 = (B - 2s)/(2\cos\varepsilon)$ and $t_2 = s - B \in (-1, 0)$. Since $2 - B < 1 <
2\cos\varepsilon$, $|t_1| < (2 - B)/(2\cos\varepsilon) < 1$. By Lemma~\ref{lem:chord} the steps are realised; the last hit is
perpendicular; the only zero of an offset is $t_1 = 0$ at the centre $B/2$; and at $s = B - 1$, $t_2 = -1$.

\emph{The bottom fan.} The steps $(m, m-1, m-2, m-2, m-2, m-2, m-1, m)$ give, by \eqref{eq:recursion}, the palindromic
incidences $(\varepsilon, 2\alpha, \varepsilon + 2\alpha, 2\alpha, \varepsilon + 2\alpha, 2\alpha, \varepsilon, 0)$, all in
$[0, 3\alpha) \subset [0, \pi/2)$, and the moments
\[ p_{2i-1} = -s + B + (i - 1)\zeta, \quad p_{2i} = s - B + \sigma - (i - 1)\zeta \quad (i \le 3), \quad p_7 = s^* - s, \]
with $s^* := 2B - 3\sigma + 2d = B - 1$ at a root. By Lemma~\ref{lem:reversal} (with $c = s^*$) the sequence lives on $(0,
s^*)$ with $t_{8-\nu}(s^* - s) = -t_\nu(s)$, and as each $t_\nu$ is affine and non-constant, $|t_\nu| < 1$ on $(0, s^*)$ as
soon as $|t_\nu(0)| \le 1$ and $|t_{8-\nu}(0)| \le 1$. By \eqref{eq:Wroot},
\begin{gather*} t_1(0) = \frac{B}{2\cos\varepsilon}, \quad t_7(0) = \frac{B - 2}{2\cos\varepsilon}, \quad t_2(0) = \frac{\sigma -
2B}{\sigma - 2}, \quad t_6(0) = -1, \\ t_4(0) = \frac{1 - B}{\sigma - 2}, \quad t_3(0) = \frac{3B - \sigma - 1}{4\cos(\varepsilon +
2\alpha)}, \quad t_5(0) = \frac{\sigma + B - 3}{4\cos(\varepsilon + 2\alpha)}. \end{gather*}
For $t_5$, the identity $4\cos(\varepsilon + 2\alpha) - (\sigma + B - 3) = (8\sin(\varepsilon/2)/\sin\alpha)\cos(3\alpha +
\varepsilon/2)$ (valid at a root) and $\cos(3\alpha + \varepsilon/2) = \sin((m-3)\alpha) \ge 0$ give $0 < t_5(0) \le 1$,
with equality only at $m = 3$, a graze of $A$ at the end $s^*$. The others lie in $[-1, 1]$ when
\[ \text{(a)}\ 1 < B < 2\cos\varepsilon, \qquad \text{(b)}\ 3B < \sigma + 1, \qquad \text{(c)}\ \sigma + 1 - 3B <
4\cos(\varepsilon + 2\alpha); \]
(b) gives $B < (\sigma + 1)/3 \le \sigma/2$, so $t_2(0) \in [0, 1)$, and $\zeta > 0$. Then $p_{2i-1} > B - s^* = 1$, $p_7 >
0$ and $p_{2i} \ge p_6 = s + 1$ on $(0, s^*)$: every step keeps the sign $+$, and Lemma~\ref{lem:chord} applies at every
hit. For $\nu \ne 4$ the values $t_\nu(0)$ and $t_\nu(s^*) = -t_{8-\nu}(0)$ do not have opposite signs (the pairs $(t_1,
t_7)$, $(t_2, t_6)$, $(t_3, t_5)$ at $0$ have signs $(+, -)$, $(\ge 0, -)$, $(-, +)$), so $t_\nu$ has no zero on $(0,
s^*)$; $t_4$ is odd about $s^*/2$ and vanishes only there. The last hit returns at offset $s - s^* \in (-1, 0)$.

\emph{Counting.} On neither fan does a moment vanish or an offset reach $\pm1$, so no vertex is grazed inside a fan; the
fans meet at $s = B - 1$, and in each the only zero of an offset is at the centre, a hit on an image of $R$ that splits the fan
into its two beams. So $n(\alpha) = 4$.

\emph{The inequalities.} (a): $B > 1$ by \eqref{eq:Wroot}, and $B < 2\cos\varepsilon$ is $\tan\varepsilon < \tan\alpha$. Let $m
\ge 4$, so $\alpha \le \pi/8$. (c): by (a), $\sigma + 1 - 3B < \sigma - 2 = 2\cos 2\alpha$, and $2\cos 2\alpha < 4\cos 3\alpha
< 4\cos(\varepsilon + 2\alpha)$, the first because $4\cos 3\alpha - 2\cos 2\alpha$ decreases on $[0, \pi/8]$ and is
positive at $\pi/8$. (b): by \eqref{eq:Wroot} with $\sigma < 4$ and $\varepsilon < \alpha$, $B < 1 + 16\sin^2(\alpha/2)/(1 +
2\cos 2\alpha)$, so (b) follows from $48\sin^2(\alpha/2) < 2\cos 2\alpha\,(1 + 2\cos 2\alpha)$, whose left side increases
and right side decreases on $(0, \pi/8]$, and which holds at $\pi/8$. At $m = 3$ everything is a polynomial in $\sigma$: $\varepsilon + 2\alpha = \pi - 4\alpha$, so $4\cos(\varepsilon + 2\alpha) =
4 - 2(\sigma - 2)^2$, and $B = 2\cot\alpha\sin 6\alpha = \sigma^3 - 4\sigma^2 + 3\sigma = -2\sigma^2 + 7\sigma - 1$ modulo the
cubic $\sigma^3 - 2\sigma^2 - 4\sigma + 1$. So (b) is $6\sigma^2 - 20\sigma + 4 > 0$ and (c) is $-8\sigma^2 + 28\sigma - 8 > 0$.
The cubic changes sign on $[3.16, 3.17]$, so the root has $3.16 < \sigma < 3.17$; there the first quadratic is increasing and
positive at $3.16$, and the second decreasing and positive at $3.17$.

\emph{Irrationality.} By $\sin((2m+1)\alpha) + \sin((2m-3)\alpha) = 2\cos 2\alpha\sin((2m-1)\alpha)$, the left side of
\eqref{eq:W} is $V := (3 + 2\cos 2\alpha)\sin((2m-1)\alpha) + \sin((2m-3)\alpha) - 2\sin\alpha - 3\sin 3\alpha$. On $(0,
\pi/(2m+1)]$ concavity of $\sin$ gives $\sin((2m-1)\alpha) \ge \sin 2\alpha$ and $\sin((2m-3)\alpha) \ge \min(\sin 3\alpha,
\sin 4\alpha)$, so with $\kappa = \cos\alpha \ge \cos(\pi/7)$, $V \ge 2\kappa\sin\alpha\,(2\kappa - 1)^2 > 0$ or $V \ge \sin\alpha\,(16\kappa^3
- 12\kappa^2 - 2\kappa + 1) > 0$, as the minimum is $\sin 3\alpha$ or $\sin 4\alpha$. Since $\sin(k\alpha)/\sin\alpha$ is a polynomial in $\sigma$ with integer coefficients for odd $k$,
$V/\sin\alpha = E(\sigma)$ with $E \in \Z[X]$, positive on $(0, \pi/(2m+1)]$, and Lemma~\ref{lem:galois} applies. \qed

\section{The census certificates}\label{app:computer}

The census and the other numerical statements (Section~\ref{sec:census}, Remark~\ref{rem:ST}(b), Section~\ref{sec:open}) are computations; no proof uses them. \emph{Code availability.} The programs and their outputs are deposited at
\url{https://github.com/josh-boorstein/billiards}, directory \texttt{irrational\_beams/}, whose manifest maps each one to the
statement it supports; \texttt{run\_all.py} reruns them and checks every record against the figures printed here. The version
used here is release v1.8, at Zenodo as \href{https://doi.org/10.5281/zenodo.25023471}{doi:10.5281/zenodo.25023471}.


\emph{The census of Section~\ref{sec:census}.} Each candidate angle is given by a polynomial $E(\sigma)$ and an isolating
interval. The polynomial is computed exactly and factored, the factor vanishing at the angle is isolated, and every beam is
traced exactly in the number field until it closes, and a point is certified only if the exact beam intervals tile
$(0, 1)$ with exactly equal shared ends; every sign is decided by an interval enclosure that excludes $0$. The output is the list of beams with their numbers of reflections and the
minimal polynomial of $\sigma$.

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The census and the other numerical statements are done by the code
deposited with the paper (Appendix~\ref{app:computer}) and enter no proof. The author takes responsibility for its content.

\end{document}